\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{navy}{HTML}{123D62}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy]{hyperref}
\hypersetup{pdftitle={How Large Can Menus Be and Still Hide the Full-Menu Winner?},pdfauthor={Ryan Saklad}}

\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newtheorem{ex}[thm]{Example}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\arcosh}{arcosh}

\title{How Large Can Menus Be and Still Hide the Full-Menu Winner?}
\author{Ryan Saklad}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Suppose we know how often each member of every menu of at most $h$ names is chosen. Can two distributions on strict rankings give exactly these same shares while having no possible winner in common on the full menu of $n$ names? Let $H(n)$ be the largest width $h$ for which such a pair exists. We prove $H(n)=\frac\pi2\sqrt n+O(1)$. Werby's bound on the multiplicity of a zero at $1$ of a polynomial with constant term $1$ and coefficients in $[-1,1]$ gives $H(n)<\frac\pi2\sqrt n-1$. A direct construction from such polynomials gives the lower constant $\pi/(2\sqrt2)$. We reach $\pi/2$ by rounding a cosine grid and correcting its moments, with an unspecified additive constant. Exact certificates determine $H(n)$ for $2\le n\le147$. In this range it equals the largest multiplicity in the polynomial problem except at $92$ and $118$, where it falls short by one.
\end{abstract}

\section{The question}\label{sec:question}

Head-to-head polls and short product lists give choice shares on small menus. A forecast may require the shares on a much larger menu. In a random utility model without ties, each person draws a strict ranking and chooses the highest-ranked name on offer. Suppose we know the exact choice shares for every menu of at most $h$ names. Can two populations that agree on all these shares have disjoint sets of possible winners on the full menu? With $50$ names the answer is yes even for $h=10$, which means agreement on more than thirteen billion menus (Theorem~\ref{thm:exact}).

The smallest example with agreement on all pairs has four candidates $a,b,c,d$. In the first electorate half of the voters hold the ranking $a>b>c>d$ and half hold its reverse $d>c>b>a$. In the second, half hold $b>a>d>c$ and half hold its reverse $c>d>a>b$. A ranking and its reverse split every pair evenly, so all six head-to-head shares equal $1/2$ in both electorates, and data on pairs cannot tell them apart. Yet the favourite among all four is $a$ or $d$ in the first electorate and $b$ or $c$ in the second. Menus of three do tell them apart. On $\{a,b,c\}$ the first electorate chooses $a$ or $c$ and the second $b$ or $c$. With three candidates the same cannot happen. If no candidate could be the favourite in both electorates, one of the electorates would have a single possible favourite. That candidate would win both of its pairs unanimously there, hence also in the other electorate, and would be the favourite there too.

How far does this go? Fix a set of $n\ge2$ names. A \emph{ranking law} is a probability distribution on the $n!$ strict rankings of the names, which is a random utility model without ties. A \emph{menu} is a nonempty set $S$ of names, and the \emph{full menu} is the set of all $n$ names. The \emph{winner} of $S$ in a ranking is its top-ranked member, and a ranking law $P$ gives each $x\in S$ the \emph{share} $P[x\text{ wins }S]$. For an integer $1\le h\le n$, two laws \emph{agree through width $h$} if they give the same shares on every menu of at most $h$ names. We write $H(n)$ for the largest $h$ such that two ranking laws on $n$ names agree through width $h$ while their full-menu winners have disjoint supports. In other words, no name has a positive share of the full menu under both laws. Any two distinct deterministic favourites give agreement on singletons, whereas agreement on the full menu precludes disjoint supports. Thus $1\le H(n)\le n-1$. The example shows $H(4)\ge2$, and the argument for three candidates shows $H(3)=1$.

\begin{thm}\label{thm:main}
For every $n\ge2$,
\[
H(n)\ \le\ \left\lfloor\frac{\pi}{2\arcsin(1/\sqrt n)}\right\rfloor-1\ <\ \frac{\pi}{2}\sqrt n-1 .
\]
There is an absolute constant $K$, which we do not compute, such that $H(n)\ge\frac{\pi}{2}\sqrt n-K$ for every $n\ge2$. Hence $H(n)=\frac{\pi}{2}\sqrt n+O(1)$.
\end{thm}

The upper bound follows from a counting identity and a theorem of Werby \cite{Werby}, whose short proof we give in Section~\ref{sec:upper}. The main work is the lower bound. For every sufficiently large even $n$, our construction comes within a fixed integer $\beta$ of the floor bound in Theorem~\ref{thm:main}. For odd $n$ we put one extra name last. The estimates in our proof give very large constants. For example, the interpolation step uses Lemma~\ref{lem:gridbound} with $D=4$, and the constant that its proof gives there is $2\cdot214^{214}>10^{499}$. For every $n\ge2$ we also prove the explicit bounds
\begin{equation}\label{eq:explicit}
H(n)>\tfrac\pi2\sqrt{\lfloor n/2\rfloor-1}-2\qquad\text{and}\qquad H(n)>\sqrt n-\tfrac32 .
\end{equation}
The first bound, about $1.11\sqrt n$, follows from Werby's computer-assisted lower bound in the polynomial problem (Remark~\ref{rem:halving}). The second has an elementary proof (Remark~\ref{rem:squares}). The construction in Section~\ref{sec:construction} raises the leading constant to $\pi/2$.

The polynomial problem is the following. For $n\ge1$ let $c_0(n)$ be the largest order of a zero at $1$ of a real polynomial $\sum_{r=0}^{n-1}u_rx^r$ with $u_0=1$ and all $|u_r|\le1$. In particular, $c_0(1)=0$. Lemma~\ref{lem:rank} says that $H(n)\le c_0(n)$.

\begin{thm}[Exact values, computer-assisted]\label{thm:exact}
For $2\le n\le 147$ the value of $H(n)$ is given by Table~\ref{tab:exact}. In this range $H(n)=c_0(n)$ except at $n=92$ and $n=118$, where $H(n)=c_0(n)-1$, and $\frac\pi2\sqrt n-H(n)$ lies between $1.09$ and $2.09$.
\end{thm}

\begin{table}[h]
\centering\small\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{l|ccccccccccccccccc}
\toprule
width $h$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17\\
\midrule
$H(n)\ge h$ from $n=$ & 2 & 4 & 7 & 11 & 16 & 21 & 27 & 34 & 42 & 50 & 60 & 70 & 81 & \textbf{93} & 105 & \textbf{119} & 133\\
$c_0(n)\ge h$ from $n=$ & 2 & 4 & 7 & 11 & 16 & 21 & 27 & 34 & 42 & 50 & 60 & 70 & 81 & 92 & 105 & 118 & 133\\
Theorem~\ref{thm:main} allows $h$ from $n=$ & 2 & 4 & 7 & 11 & 15 & 21 & 27 & 34 & 41 & 50 & 59 & 69 & 80 & 92 & 105 & 118 & 132\\
\bottomrule
\end{tabular}
\caption{The least number of names for each width. For $2\le n\le147$, $H(n)$ is the largest $h$ whose entry in the first row is at most $n$. Theorem~\ref{thm:main} first allows width $18$ at $n=147$, where Table~\ref{tab:zeros} excludes it. The second row is due to Werby \cite{Werby}. The last row is $\lceil1/\sin^2(\pi/(2(h+1)))\rceil$.}\label{tab:exact}
\end{table}

The first row is supported by pairs of laws with rational weights and, at the two exceptional sizes, by polynomials separating two classes of rankings. Section~\ref{sec:exact} explains how to check these certificates and how to compute the greatest possible total variation distance between the two full-menu winner distributions. This distance equals $1$ exactly when $h\le H(n)$. When every proper menu is observed, it is $1/\binom{n-1}{\lfloor(n-1)/2\rfloor}$.

\paragraph{Earlier work on menus.}
Block and Marschak \cite{BlockMarschak} studied random orderings as models of choice. Falmagne \cite{Falmagne} characterized the tables of shares they produce. Even the shares on \emph{all} menus can leave the ranking law undetermined \cite[p.~711]{BarberaPattanaik}. In an example of Fishburn \cite{Fishburn}, reproduced in \cite[Example~1]{Turansick}, one law is uniform on $a>b>c>d$ and $b>a>d>c$ and the other on $a>b>d>c$ and $b>a>c>d$. Yellott \cite[Table~1]{Yellott} gives non-uniform laws on the rankings of four names for which every share on a menu $S$ is $1/|S|$. For every $n\ge4$ two laws without a common ranking can give the same shares on every menu \cite[Lemma~6.1]{CKT}.

Chierichetti, Kumar and Tomkins \cite[Theorems~5.1 and~5.3]{CKT} asked how much small menus say about large ones. For $n=2^i$ they gave two laws that agree through width $i$ and have disjoint full-menu winner supports. Each law comes from a binary sequence. The names are split into two groups, and the members of each group are placed in uniformly random order at the positions of one of the two symbols. With a reconstruction bound for sequences \cite{DudikSchulman} the same passage gives width $2^{\Theta(\sqrt{\log n})}$ for infinitely many $n$. We apply it to random sequences in Section~\ref{sec:twocolour}.

At fixed small prediction error the required width has order $\sqrt n$. Using approximate inclusion--exclusion \cite{LinialNisan,KLS,Sherstov}, Chierichetti, Giacchini, Kumar, Panconesi and Tomkins \cite[Theorem~3]{CGKPT} bounded the difference in each full-menu share by $\epsilon$ given agreement through width $O(\sqrt{n\log(1/\epsilon)})$, for $2^{1-n}<\epsilon<1/3$. For each fixed $0<\epsilon<1$ and all sufficiently large $n$, two laws can agree through width $\lfloor c\sqrt{(n-1)\epsilon}\rfloor$ while one full-menu share differs by more than $1-\epsilon$ \cite[Theorem~12]{CGKPT}. For prediction of the whole winner distribution with total variation error $0<\epsilon\le1/4$, Nunley's bound for a specified menu \cite[Theorem~3, $s=n$, $t=1$]{Nunley} gives the order $\min\{n,\sqrt{n\log(1/\epsilon)}\}$. This already gives $H(n)=O(\sqrt n)$. A discrepancy of $1-\epsilon$ for every fixed $\epsilon$ leaves open whether the supports can be disjoint. The laws of \cite[Theorem~12]{CGKPT} cannot settle this, because the names above the designated one stand in uniformly random order. By agreement on pairs, a name that can stand above the designated one under one law can do so under both, and it can then win the full menu under both. If there is no such name, the designated one always wins.

A related problem asks how often one name can win when the shares on every menu of at most $k$ names are uniform. For $n>k$ it can win the full menu with probability at least $1/(\lceil(k+1)/2\rceil\lfloor(k+1)/2\rfloor)$. For fixed $k$ this is asymptotically optimal as $n\to\infty$ \cite[Theorems~1 and~2]{CGKPT2}.

Even above $H(n)$ the shares can differ. In the construction of \cite[proof of Theorem~4.2]{CKT}, write rankings with the winner first. Choose a uniformly random subset of the other $n-1$ names to precede a designated name, conditional on even or odd cardinality, and permute each side uniformly. On a proper menu containing the designated name, an omitted rival makes the parity invisible. On menus without it the winner is uniform. Only the empty subset gives the designated name a win on the full menu, so its shares are $2^{2-n}$ and $0$, respectively. Nunley \cite[proof of Theorem~10]{Nunley} obtains this separation with fixed orders, increasing before the designated name and decreasing after it.

More structure can restore identification, or at least exclude disjoint winner supports. If known points in the plane are ranked by projection onto a random direction without ties, pairs and triples determine the ranking law \cite[Theorem~1]{SakladMenus}. For a fixed number $k\ge2$ of Luce rules and sufficiently many names, menus of at most $k+2$ names generically determine a mixture of the rules, up to relabelling the rules and rescaling their utilities \cite[Corollary~1]{Suleymanov}. If the utilities of the names are independent under one law $P$, as in the laws with uniform shares of \cite[supplement, Section~A.1]{CGKPT2}, agreement on pairs already excludes disjoint winner supports. Indeed, if $Q$ agrees with $P$ on pairs, the multiplicative inequality of Sattath and Tversky \cite[Section~1]{McCauslandMarley} gives
\[
 P[x\text{ wins}]\ \ge\ \prod_{y\ne x}P[x\text{ beats }y]\ =\ \prod_{y\ne x}Q[x\text{ beats }y]\ \ge\ Q[x\text{ wins}]^{n-1}
\]
on the full menu for every name $x$. So every possible winner under $Q$ is possible under $P$.

\paragraph{Earlier work on the polynomial problem.}
Borwein, Erd\'elyi and K\'os \cite[Theorems~2.4 and~2.5]{BEK} proved $\lfloor\sqrt n\rfloor-1\le c_0(n)\le\frac{16}7\sqrt{n-1}+4$. Dubickas \cite{Dubickas} improved the upper constant to $21/13$ for large $n$. Foster and Krasikov \cite[Theorem~1.4]{FosterKrasikov} gave a bound with leading constant $2\sqrt{\ln2}$ for all $n$. In December 2026 Werby \cite{Werby} proved $c^*(n)-1\le c_0(n)\le c^*(n)$ with $c^*(n)=\lfloor\pi/(2\arcsin(1/\sqrt n))\rfloor-1$, for real and for complex coefficients, and determined $c_0(n)$ for $n\le200$. McBee \cite[Theorem~1]{McBee} obtained the limit $\pi/2$ for the maximum multiplicity divided by $\sqrt n$, even for coefficients of modulus one. He also showed that for $u_0=1$ and multiplicities asymptotic to $\frac\pi2\sqrt n$, each fixed $u_r$ tends to $(-1)^{\lfloor\sqrt r\rfloor}$. The alternating runs in this sign pattern motivate the blocks of our construction, and they cannot be avoided. Take pairs of laws that have disjoint winner supports and agree through width $(\frac\pi2-o(1))\sqrt n$, and colour the possible winners under the first law red. By the proof of Lemma~\ref{lem:rank} and McBee's theorem, the probability that position $r$ is red tends, for each fixed $r$, to $1$ under one law and to $0$ under the other. The limit is $1$ under the first law exactly when $\lfloor\sqrt r\rfloor$ is even.

The reduction $H(n)\le c_0(n)$ rests on a known count. A name with $\ell$ names below it wins $\binom\ell{s-1}$ menus of size $s$ \cite[Lemma~4]{Nunley}, \cite[supplement, Section~A.2]{CGKPT2}, and sums with the same binomial coefficients occur in the reconstruction of sequences from subsequences \cite{KrasikovRoditty,Scott,DudikSchulman}. Werby \cite[Lemma~3.1 and the remark after it]{WerbyWindows} passes in the same way from averages over random sets of a given size to a zero of high order at $1$. We apply the count to all possible winners of one law together, which makes the constant coefficient equal to $1$. Nunley's recovery lemma \cite[Lemma~5]{Nunley} gives the corresponding dual bound for nonnegative test polynomials. The bound $c_0(n)\le c^*(n)$ is Werby's. It also follows from the classical Bohr--Favard inequality \cite{Bohr,Favard} (Remark~\ref{rem:bohr}). Our contribution is a construction of ranking laws attaining the leading constant $\pi/2$ with bounded additive loss. The finite certificates show both when mixtures improve on individual words and where the polynomial upper bound fails to be attained.

\paragraph{Where $\sqrt n$ and $\pi/2$ come from.}
A name in position $r$ of a ranking (counting from $0$) wins exactly $\binom{n-1-r}{j}$ of the menus of size $j+1$ that contain it. Colour red the names that can win the full menu under the first law. Agreement through width $h$ then implies that the difference $u_r$ between the two probabilities that position $r$ is red is orthogonal to every polynomial in $r$ of degree less than $h$, while $u_0=1$ and $|u_r|\le1$. If position $r$ is drawn as the interval $[r,r+1)$, the extremal sign pattern on $[0,n)$ is the sign of the Chebyshev polynomial $U_h(1-2x/n)$ \cite[Lemma~3.2]{Werby}, whose first sign change is at $x=n\sin^2(\pi/(2(h+1)))$. Since $u_0=1$, the first sign change must occur at or beyond the right endpoint of $[0,1)$, which is the upper bound of Theorem~\ref{thm:main}.

For the lower bound one must build ranking laws, and the condition on $u$ is only one of many. We use two colours with $m=\lfloor n/2\rfloor$ names each and laws that are exchangeable within each colour. Agreement through width $h$ becomes a moment condition on the matrix $F(x,y)$ of differences, between the two laws, of the probabilities that the $x$-th red name from the top is ranked above the $y$-th blue name from the top (Lemma~\ref{lem:twocolour}). Signed sums of indicator functions of squares placed along the diagonal can be realized as such matrices if the weights of the squares are not too large (Lemma~\ref{lem:chains}). With squares of side $1$ the moment condition is the condition on $u$ for $m$ positions instead of $n$, which costs the factor $\sqrt2$. Larger squares recover it. Using polynomial summation to allow fractional corners, the moment condition for $h=L-1$ holds exactly for $L-1$ squares with alternating signs and sides $\sin(j\pi/L)/\sin(\pi/L)$, $1\le j\le L-1$ (Lemma~\ref{lem:identity}). This identity is a form of a cancellation theorem for sequences of control pulses \cite{Uhrig,YangLiu,UhrigLidar}, as we explain after the lemma. The sides add up to $1/(2\sin^2(\pi/(2L)))$, so if they were integers, the construction would meet the upper bound of Theorem~\ref{thm:main} with equality. For $L=3$ both sides are $1$, giving the two words RBBR and BRRB on four candidates. For $L\ge4$ the second side $2\cos(\pi/L)$ lies strictly between $1$ and $2$. Rounding the corners perturbs the moments, which we must restore exactly. We do this with small signed corrections near the square that they correct (Lemma~\ref{lem:interp}), and we make room for them by lowering the weights of the squares slightly, at the cost of a bounded loss of width. Lee \cite[Theorem~1]{Lee} also rounds the extrema of a Chebyshev polynomial to integers, to find the best uniform approximation of the OR function by polynomials of a given degree. Here two coordinates are rounded at once, and the corrections must respect the weight condition of Lemma~\ref{lem:chains}.

\section{The upper bound}\label{sec:upper}

\begin{lem}\label{lem:rank}
$H(n)\le c_0(n)$.
\end{lem}

\begin{proof}
Let $P,Q$ agree through width $h$ with disjoint full-menu winner supports. Let $R$ be the set of names with a positive full-menu share under $P$, and call its members red. For a ranking $\sigma$ and $1\le s\le h$, count the pairs $(S,x)$ with $|S|=s$, $x\in S\cap R$ and $x$ the winner of $S$ in $\sigma$. A red name in position $r$ wins the $\binom{n-1-r}{s-1}$ menus formed with $s-1$ names below it \cite[Lemma~4]{Nunley}, so the count is $\sum_{r=0}^{n-1}\one[\text{position }r\text{ is red in }\sigma]\binom{n-1-r}{s-1}$. Its expectation is the sum over all menus of size $s$ of the red shares, which is the same under $P$ and $Q$. With $u_r=P[\text{position }r\text{ is red}]-Q[\text{position }r\text{ is red}]$ this gives
\[
\sum_{r=0}^{n-1}u_r\binom{n-1-r}{j}=0\qquad(0\le j<h).
\]
The polynomials $r\mapsto\binom{n-1-r}{j}$, $0\le j<h$, span the polynomials of degree less than $h$, so $\sum_r u_rr^j=0$ for $j<h$, which also holds with $r^j$ replaced by $j!\binom rj$. These last sums are the derivatives of $\sum_ru_rx^r$ at $1$ of orders $j<h$, giving divisibility by $(x-1)^h$. Finally $|u_r|\le1$, and $u_0=1-0$ because the top name is red with probability $1$ under $P$ and $0$ under $Q$.
\end{proof}

\begin{prop}[Werby {\cite[Theorem~3.3]{Werby}}]\label{prop:werby}
For integers $n\ge2$ and $h\ge1$, if $u_0=1$, $|u_r|\le1$ and $\sum_{r=0}^{n-1}u_rr^j=0$ for $0\le j<h$, then $\sin^2\!\bigl(\pi/(2(h+1))\bigr)\ge1/n$. Hence \mbox{$c_0(n)\le\lfloor\pi/(2\arcsin(1/\sqrt n))\rfloor-1$}.
\end{prop}

\begin{proof}
Define $g$ on $[0,1)$ by $g(t)=u_{\lfloor nt\rfloor}$. If $f$ is a polynomial of degree less than $h$ with antiderivative $\Phi$, then $\int_0^1gf=\sum_ru_r\bigl(\Phi(\tfrac{r+1}n)-\Phi(\tfrac rn)\bigr)$, and $r\mapsto\Phi(\frac{r+1}n)-\Phi(\frac rn)$ is a polynomial in $r$ of degree less than $h$. So $\int_0^1gf=0$.

Let $s(t)=\sgn U_h(1-2t)$, where $U_h(\cos\varphi)=\sin((h+1)\varphi)/\sin\varphi$. We claim $\int_0^1sf=0$ for every polynomial $f$ of degree less than $h$. Substituting $t=(1-\cos\varphi)/2$ turns the integral into $\frac12\int_0^\pi\sgn(\sin((h+1)\varphi))\,f\bigl(\tfrac{1-\cos\varphi}{2}\bigr)\sin\varphi\,d\varphi$. Here $f(\frac{1-\cos\varphi}2)\sin\varphi$ is a combination of $\sin(k\varphi)$, $1\le k\le h$, and the integrand is even, so it suffices that $\int_{-\pi}^{\pi}e^{ik\varphi}\sgn(\sin((h+1)\varphi))\,d\varphi=0$ for $1\le k\le h$. The square wave is invariant under the shift $\varphi\mapsto\varphi+2\pi/(h+1)$, so the integral equals itself times $e^{2\pi ik/(h+1)}\ne1$.

The zeros of $U_h(1-2t)$ in $(0,1)$ are $z_k=\sin^2(k\pi/(2(h+1)))$, $1\le k\le h$, and $s=1$ on $[0,z_1)$. Suppose $1/n>z_1$. The polynomial $f(t)=U_h(1-2t)/(z_1-t)$ has degree $h-1$, so $\int_0^1(g-s)f=0$. On $[0,z_1)$ we have $g=1=s$. For $t>z_1$ the sign of $f(t)$ is $-s(t)$, so $(g-s)f=(1-gs)|f|\ge0$ because $|g|\le1$. On the nonempty interval between $z_1$ and $\min(1/n,z_2)$ (or $\min(1/n,1)$ if $h=1$) we have $g=1$ and $s=-1$, so the integrand is $2|f|>0$. This contradicts $\int_0^1(g-s)f=0$. Therefore $z_1\ge1/n$, that is, $h+1\le\pi/(2\arcsin(1/\sqrt n))$.
\end{proof}

Since $\arcsin x>x$ for $0<x<1$, Lemma~\ref{lem:rank} and Proposition~\ref{prop:werby} give the upper bound of Theorem~\ref{thm:main}.

\begin{rem}\label{rem:bohr}
Proposition~\ref{prop:werby} also follows from the Bohr--Favard inequality \cite{Bohr,Favard}. If a Lipschitz function $G$ of period $2\pi$ has no frequency in $[-h,h]$, then
\[
 \|G\|_\infty\le\frac{\pi}{2(h+1)}\|G'\|_\infty ,
\]
where the derivative norm is the essential supremum. Bohr \cite[pp.~274--275]{Bohr} proved this for trigonometric polynomials. See also \cite[Theorem~F]{Kryakin}. Indeed, the Fej\'er means of $G$ have the same missing frequencies and converge uniformly to $G$. Their derivatives are the Fej\'er means of the almost everywhere derivative $G'$, bounded by $\|G'\|_\infty$ because the normalized kernels are nonnegative with integral one. Passing to the limit proves the stated form.

Extend $g(\varphi)=u_{\lfloor n\sin^2(\varphi/2)\rfloor}$ on $(0,\pi)$ to an odd function of period $2\pi$. The substitution above and $\sin(k\varphi)=U_{k-1}(\cos\varphi)\sin\varphi$ show that $g$ is orthogonal to $\sin(k\varphi)$ for $1\le k\le h$. Oddness removes the cosine and constant terms. Its mean-zero primitive $G$ is periodic, is Lipschitz with $\|G'\|_\infty\le1$, and has the required spectral gap by integration by parts. Since $g=1$ on $(0,2\arcsin(1/\sqrt n))$, we get $2\arcsin(1/\sqrt n)\le2\|G\|_\infty\le\pi/(h+1)$.
\end{rem}

\section{Two colours and chains of rectangles}\label{sec:twocolour}

Fix $m$ red names and $m'$ blue names with $m,m'\ge1$ and $m+m'\le n$. In Section~\ref{sec:construction} both class sizes are $\lfloor n/2\rfloor$. A \emph{word} is a sequence of $m$ letters R and $m'$ letters B. Its red letters are numbered $0,\dots,m-1$ in order of appearance, and its blue letters $0,\dots,m'-1$. To turn a law on words into a ranking law, draw a word. Assign the names of each colour to its letters by a uniformly random bijection, independently for the two colours. Put the remaining names last in a fixed order. For single words this is the passage from sequences to rankings in \cite[proof of Theorem~5.1]{CKT}.

\begin{lem}\label{lem:twocolour}
Let $P_+$ and $P_-$ be laws on words and let
\[
F(x,y)=P_+[\text{red }x\text{ precedes blue }y]-P_-[\text{red }x\text{ precedes blue }y]\qquad(0\le x<m,\ 0\le y<m').
\]
If $F(0,0)=1$ and
\begin{equation}\label{eq:moments}
\sum_{x=0}^{m-1}\sum_{y=0}^{m'-1}F(x,y)\,p(x)\,q(y)=0\qquad\text{for all polynomials with }\deg p+\deg q\le h-2,
\end{equation}
then the two ranking laws agree through width $h$ and have disjoint full-menu winner supports. So $H(n)\ge h$.
\end{lem}

\begin{proof}
$F(0,0)=1$ means that the word starts with R almost surely under $P_+$ and with B almost surely under $P_-$, so the full-menu winner is red under the first law and blue under the second. Consider a menu of at most $h$ names, $k$ of them red and $l$ blue. If $k=l=0$, its winner is the same fixed name under both laws. Otherwise an uncoloured name never wins it. Both laws are invariant under permutations of the red names and of the blue names. If exactly one of $k,l$ is $0$, the winner is therefore uniform on the coloured names of the menu under both laws. If both are positive, it suffices that the probability that the winner is red is the same. Given the word, the red names of the menu occupy a uniformly random $k$-set of red letters, whose least element is $x$ with probability $\binom{m-1-x}{k-1}/\binom mk$, and independently the least blue letter of the menu is $y$ with probability $\binom{m'-1-y}{l-1}/\binom{m'}l$. The winner is red exactly when red $x$ precedes blue $y$. Hence the difference of the two probabilities of a red winner is $\sum_{x,y}F(x,y)\binom{m-1-x}{k-1}\binom{m'-1-y}{l-1}$ divided by $\binom mk\binom{m'}l$, which vanishes by \eqref{eq:moments} because the degrees add to $k+l-2\le h-2$.
\end{proof}

\begin{rem}\label{rem:halving}
A polynomial with a zero of high order at $1$ gives ranking laws directly, on twice as many names. Let $m=m'=\lfloor n/2\rfloor$ and $c=c_0(m)$, and let $u_0=1$, $|u_x|\le1$ and $\sum_{x=0}^{m-1}u_xx^j=0$ for $0\le j<c$. Write a word as $m$ consecutive pairs of letters. Independently for different $x$, let the $x$-th pair be RB with probability $(1+u_x)/2$ under $P_+$ and $(1-u_x)/2$ under $P_-$, and BR otherwise. Red $x$ precedes blue $y$ if $x<y$, follows it if $x>y$, and for $x=y$ precedes it exactly when the $x$-th pair is RB. So $F(x,y)=u_x\one[x=y]$, and the sum in \eqref{eq:moments} is $\sum_xu_xp(x)q(x)$, which vanishes for $\deg p+\deg q\le c-1$. Lemma~\ref{lem:twocolour} with $h=c+1$ gives
\[
H(n)\ \ge\ c_0(\lfloor n/2\rfloor)+1\qquad(n\ge2).
\]
Since $c_0(m)>\frac\pi2\sqrt{m-1}-3$ for $m\ge2$ \cite[Corollary~1.2]{Werby}, this proves the first bound in \eqref{eq:explicit} for $n\ge4$. For $n=2,3$ it follows from $H(n)\ge1$. The constant here is $\frac{\pi}{2\sqrt2}$ in place of $\frac\pi2$. For $m=2$ and $u=(1,-1)$ the two words are RBBR and BRRB.
\end{rem}

A \emph{rectangle} is a set $[a,b)\times[c,d)$ of integer points, where $0\le a<b\le m$ and $0\le c<d\le m'$ are integers. Write $R\prec R'$ if $b\le a'$ and $d\le c'$, so the rectangle $R'$ lies weakly above and to the right of the upper right corner of $R$. This is a strict partial order on any finite list of rectangles. Equal rectangles listed twice are incomparable.

\begin{lem}\label{lem:chains}
Let $R_1,\dots,R_N$ be a list of rectangles with real weights $w_1,\dots,w_N$ such that
\begin{equation}\label{eq:antichain}
\sum_{i\in A}|w_i|\le1\qquad\text{for every antichain }A\text{ of the list}.
\end{equation}
Then there are laws $P_+,P_-$ on words whose matrix $F$ equals $\sum_iw_i\one_{R_i}$.
\end{lem}

\begin{proof}
\emph{One chain.} Discard rectangles of weight zero. For an empty chain use identical words. Let $R_{i_1}\prec\dots\prec R_{i_k}$ be a chain, $R_{i}=[a_i,b_i)\times[c_i,d_i)$. Build two words in parallel. Before the first rectangle write $a_{i_1}$ letters R and then $c_{i_1}$ letters B in both words. For the rectangle $R_i$ write $b_i-a_i$ letters R and $d_i-c_i$ letters B, red first in the word $W_+$ and blue first in $W_-$ if $w_i>0$, and the other way round if $w_i<0$. Between consecutive rectangles and after the last one write the missing letters, red first, in both words. The two words consist of the same segments in the same order, and each segment contains the same red and blue letters in both. A red letter $x$ and a blue letter $y$ are therefore in the same relative order in $W_+$ and $W_-$ unless they lie in the segment of some $R_i$, that is, unless $(x,y)\in R_i$, in which case red $x$ precedes blue $y$ in exactly one of the words, in $W_+$ if $w_i>0$. So $\one[\text{red }x\text{ precedes blue }y\text{ in }W_+]-\one[\dots\text{ in }W_-]=\sum_{j}\sgn(w_{i_j})\one_{R_{i_j}}(x,y)$.

\emph{A random chain.} It suffices to find a probability distribution on chains under which each $R_i$ belongs to the chain with probability $|w_i|$. Taking the pair $(W_+,W_-)$ of a random chain gives $F=\sum_i|w_i|\sgn(w_i)\one_{R_i}$. Suppose first that all $|w_i|$ are multiples of $1/M$. Replace $R_i$ by $M|w_i|$ copies, mutually incomparable and ordered like $R_i$ with respect to the other elements. An antichain of the new partial order consists of copies of the members of an antichain of the list, so it has at most $M$ elements by \eqref{eq:antichain}. By Dilworth's theorem \cite{Dilworth} the copies can be partitioned into at most $M$ chains, each containing at most one copy of each rectangle. Adding empty chains to get exactly $M$ and choosing one uniformly gives the distribution. For real weights apply this to the weights $\lfloor M|w_i|\rfloor/M$ and let $M\to\infty$ along a subsequence for which the distributions on the finite set of chains converge.
\end{proof}

\begin{rem}\label{rem:squares}
An elementary construction uses squares of sides $1,2,\ldots,K$. Put $T_k=k(k+1)/2$ and assume $T_K\le m=m'$. Give the square $[T_{k-1},T_k)^2$ weight $b_k=(-1)^{k-1}\binom{2K}{K+k}/\binom{2K}{K+1}$ for $1\le k\le K$. Up to a common factor these are the coefficients of $x^{k^2}$ in the polynomial of \cite[proof of Theorem~2.5]{BEK}. Here they multiply products of sums over blocks of lengths $1,\ldots,K$. The squares form a chain and $|b_k|\le1=b_1$, so Lemma~\ref{lem:chains} applies and $F(0,0)=1$. For a polynomial $p$ take its discrete primitive $Q_p$ satisfying $Q_p(x+1)-Q_p(x)=p(x)$. It exists by summing in the binomial basis. The sum of $p$ over the $k$-th block is
\[
 A_k(p)=Q_p(T_k)-Q_p(T_{k-1}).
\]
It is an odd polynomial in $k$ since $T_{-k}=T_{k-1}$, of degree at most $2\deg p+1$ since the leading terms cancel. Thus $g(k)=A_k(p)A_k(q)$ is even, $g(0)=0$, and $\deg g\le2(\deg p+\deg q)+2$. For $\deg p+\deg q\le K-2$, the sum in \eqref{eq:moments} vanishes by a $2K$-th difference,
\[
 \sum_{k=1}^K b_k g(k)
 =\frac{(-1)^{K+1}}{2\binom{2K}{K+1}}
   \sum_{k=-K}^K(-1)^{K+k}\binom{2K}{K+k}g(k)=0 .
\]
Hence $H(n)\ge K$ whenever $K(K+1)\le n$, giving $H(n)\ge\lfloor(\sqrt{4n+1}-1)/2\rfloor>\sqrt n-\frac32$.
\end{rem}

\begin{ex}\label{ex:seven}
Take $n=7$, $m=3$ red and $m'=4$ blue names, and let each law be a single word, $W_+=\mathrm{RBBBRRB}$ and $W_-=\mathrm{BRRBBBR}$ (the pair of \cite[Example~3]{DudikSchulman}). Red $0$ precedes every blue letter in $W_+$ and every one but blue $0$ in $W_-$. Red $1$ precedes only blue $3$ in $W_+$, and blue $1,2,3$ in $W_-$. Red $2$ precedes only blue $3$ in $W_+$ and none in $W_-$. So
\[
F=\one_{[0,1)\times[0,1)}-\one_{[1,2)\times[1,3)}+\one_{[2,3)\times[3,4)},
\]
a chain of three rectangles with alternating signs (Figure~\ref{fig:grid}). The sums of $F(x,y)$, $x\,F(x,y)$ and $y\,F(x,y)$ are $1-2+1$, $-2+2$ and $-3+3$, so the two laws agree through width $3$. On the full menu a red name always wins under the first law and never under the second. The cosine grid with $L=4$ has squares of sides $1,\sqrt2,1$. Here a $1\times2$ rectangle takes the place of the middle one.
\end{ex}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small]
\tikzset{R/.style={fill=red!22},B/.style={fill=blue!14},lab/.style={font=\footnotesize}}
\begin{scope}[scale=.5]
\foreach \c [count=\i] in {R,B,B,B,R,R,B} {\draw[\c] (\i,4) rectangle ++(1,1); \node at (\i+.5,4.5) {\c};}
\foreach \c [count=\i] in {B,R,R,B,B,B,R} {\draw[\c] (\i,2) rectangle ++(1,1); \node at (\i+.5,2.5) {\c};}
\node[left] at (1,4.5) {$W_+$}; \node[left] at (1,2.5) {$W_-$};
\end{scope}
\begin{scope}[shift={(6,.55)},scale=.62]
\fill[black!55] (0,0) rectangle (1,1); \fill[black!15] (1,1) rectangle (2,3); \fill[black!55] (2,3) rectangle (3,4);
\draw[gray!70] (0,0) grid (3,4);
\node[white] at (.5,.5) {$+$}; \node at (1.5,1.5) {$-$}; \node at (1.5,2.5) {$-$}; \node[white] at (2.5,3.5) {$+$};
\foreach \x in {0,1,2} \node[lab,below] at (\x+.5,0) {\x};
\foreach \y in {0,1,2,3} \node[lab,left] at (0,\y+.5) {\y};
\node[lab,below] at (1.5,-.55) {red $x$}; \node[lab,rotate=90] at (-1,2) {blue $y$};
\end{scope}
\begin{scope}[shift={(9.6,.15)},scale=.33]
\foreach \a/\b/\f in {0/1/55,1/2.802/15,2.802/5.049/55,5.049/7.296/15,7.296/9.098/55,9.098/10.098/15} \fill[black!\f] (\a,\a) rectangle (\b,\b);
\draw[gray!60,very thin] (0,0) grid (11,11);
\foreach \a/\b in {0/1,1/2.802,2.802/5.049,5.049/7.296,7.296/9.098,9.098/10.098} \draw (\a,\a) rectangle (\b,\b);
\foreach \x in {0,5,10} \node[lab,below] at (\x,0) {\x};
\end{scope}
\end{tikzpicture}
\caption{The two words for seven names and their matrix $F$ appear on the left (dark $+1$, light $-1$). On the right the six squares for $L=7$ have alternating signs and total side length $10.098$ to three decimal places. The fractional construction points to a threshold near $2\cdot10.098$ names for width $6$. The true threshold is $21$ (Table~\ref{tab:exact}). Section~\ref{sec:construction} treats fractional corners for large $L$.}\label{fig:grid}
\end{figure}

\section{The construction}\label{sec:construction}

Throughout this section $m=m'=\lfloor n/2\rfloor$, and $\beta\ge1$ is an integer that is fixed at the end as an absolute constant. The parameter $m$ is assumed to be large in terms of $\beta$. The letters $C,c$ denote positive absolute constants that may change from line to line. They do not depend on $m$ or on $\beta$. The proof has the following outline. With corners on a cosine grid the moment condition holds exactly, also when the $j$-th square carries a damping factor with exponent $\beta$, which costs $\beta$ units of width (Lemma~\ref{lem:identity}). The corners are then rounded to integers at random, independently in the two coordinates, and corrections restore the moments (Lemma~\ref{lem:interp}). The first square keeps weight $1$ and precedes all other rectangles. For $2\le j\le L/4$, damping lowers the weight of the $j$-th square by at least $\frac38\beta j^2/L^2$ or to at most $e^{-1}$, and the corrections that can meet a rounded copy of it in an antichain weigh at most $C_*j^2/L^2$ (Lemma~\ref{lem:eps} and \eqref{eq:local}). The later squares have weight at most $0.9$. All corrections together weigh at most $CL^{-1/2}$, so a large constant $\beta$ leaves enough room.

\subsection{The cosine grid}
Put
\[
L=\left\lfloor\frac{\pi}{2\arcsin(1/\sqrt{2m})}\right\rfloor,\qquad \alpha=\frac\pi L,\qquad \theta(x)=\arccos(1-2x/m)\quad(0\le x\le m).
\]
Thus $L-1=c^*(2m)$ is the largest width allowed by Proposition~\ref{prop:werby} for $2m$ names. The corners are
\[
t_j=\sum_{i=1}^{j}\frac{\sin(i\alpha)}{\sin\alpha}
=\frac{\cos(\alpha/2)-\cos((j+\frac12)\alpha)}{2\sin(\alpha/2)\sin\alpha}\qquad (0\le j<L).
\]
\begin{lem}\label{lem:grid}
\begin{enumerate}
\item[(a)] $t_0=0$, $t_1=1$ and $t_j-t_{j-1}=\sin(j\alpha)/\sin\alpha\ge1$ for $1\le j\le L-1$.
\item[(b)] $t_{L-1}=1/(2\sin^2(\alpha/2))\le m$, and $t_{L-1}-t_a=t_{L-1-a}$ for $0\le a\le L-1$.
\item[(c)] For $1\le a\le L/2$, $a(a+1)/\pi\le t_a\le a(a+1)/2$ and $0\le a(a+1)/2-t_a\le3a^4/L^2$.
\item[(d)] $\sqrt m\,(\theta(t_k)-\theta(t_{k-1}))\ge2/\pi$ for $1\le k\le L/2$.
\end{enumerate}
\end{lem}
\begin{proof}
(a) holds because $\alpha\le j\alpha\le\pi-\alpha$. (b) The closed form gives $t_{L-1}=\cos(\alpha/2)/(\sin(\alpha/2)\sin\alpha)$, which equals $1/(2\sin^2(\alpha/2))$. Our choice of $L$ gives $\alpha/2\ge\arcsin(1/\sqrt{2m})$, so $t_{L-1}\le m$. The symmetry follows from $\sin((L-i)\alpha)=\sin(i\alpha)$. (c) For $i\alpha\le\pi/2$ we have $\frac2\pi i\le\sin(i\alpha)/\sin\alpha\le i$, and $i-\sin(i\alpha)/\sin\alpha\le(i\alpha-\sin(i\alpha))/\sin\alpha$, which is at most $\frac\pi{12}i^3\alpha^2$. Summing over $i\le a$ gives at most $\frac{\pi^3}{48}a^2(a+1)^2/L^2\le3a^4/L^2$. (d) Since $\theta'(x)=1/\sqrt{x(m-x)}\ge1/\sqrt{mx}$, the left side is at least $(t_k-t_{k-1})/\sqrt{t_k}\ge(2k/\pi)/k$ by (c).
\end{proof}

For a nonzero polynomial $p$ take $Q_p$ as in Remark~\ref{rem:squares}, the unique polynomial with $Q_p(0)=0$ and $Q_p(x+1)-Q_p(x)=p(x)$, so that $Q_p(v)-Q_p(u)=\sum_{u\le x<v}p(x)$ for integers $u\le v$, and $\deg Q_p=\deg p+1$. For $1\le j\le L-1$ put
\[
A_j(p)=Q_p(t_j)-Q_p(t_{j-1}),\qquad b_j=(-1)^{j-1}\Bigl(\frac{1+\cos(j\alpha)}{1+\cos\alpha}\Bigr)^{\beta}.
\]
If the $t_j$ were integers, $A_j(p)$ would be the sum of $p$ over the block $[t_{j-1},t_j)$. Note $b_1=1$ and $|b_j|$ decreases in $j$.

\begin{lem}\label{lem:identity}
Let $\beta\ge0$ be an integer and $h=L-\beta-1$. If $\deg p+\deg q\le h-2$, then $\sum_{j=1}^{L-1}b_jA_j(p)A_j(q)=0$.
\end{lem}
\begin{proof}
By the closed form, $t_j$ is an affine function of $\cos((j+\frac12)\alpha)$, so
\[
Q_p(t_j)=\sum_{r=0}^{\deg p+1}\gamma_r\cos\bigl(r(j+\tfrac12)\alpha\bigr),\qquad
A_j(p)=-2\sum_{r\ge1}\gamma_r\sin\bigl(\tfrac{r\alpha}2\bigr)\sin(rj\alpha).
\]
Hence $A_j(p)A_j(q)(1+\cos(j\alpha))^\beta=G(j\alpha)$ for a cosine polynomial $G$ of degree at most $(\deg p+1)+(\deg q+1)+\beta\le L-1$ with $G(0)=G(\pi)=0$. For $0\le k\le L-1$ the sum $\sum_{j=0}^{2L-1}(-1)^j\cos(kj\pi/L)$ is the real part of a geometric sum with ratio $e^{i\pi(k+L)/L}\ne1$ over a full period, so it vanishes. Thus $\sum_{j=0}^{2L-1}(-1)^jG(j\alpha)=0$. The terms $j$ and $2L-j$ are equal and the terms $j=0,L$ vanish, so $\sum_{j=1}^{L-1}(-1)^jG(j\alpha)=0$.
\end{proof}

For $\beta=0$ this identity is a form of a known cancellation theorem for sequences of control pulses. Let $\tau=2t_{L-1}$, and let $f$ be the function on $[0,\tau]$ that starts at $1$ and changes sign at the points $t_{j-1}+t_j=\tau\sin^2(j\pi/(2L))$, $1\le j\le L-1$. These are the pulse times of Uhrig \cite[(12)]{Uhrig}. Yang and Liu \cite[(9)--(10)]{YangLiu}, in an equivalent form, and Uhrig and Lidar \cite[Appendix~B]{UhrigLidar} proved that
\[
 \int_{0<s_1<\cdots<s_r<\tau}f_1(s_1)\cdots f_r(s_r)\,ds_1\cdots ds_r=0
\]
whenever $r\le L-1$, each $f_i$ is $1$ or $f$, and an odd number of them are $f$. The path that starts at the origin with velocity $\frac12(1+f,1-f)$ runs along the lower and right sides of the square $[t_{j-1},t_j]^2$ for odd $j$ and along its left and upper sides for even $j$. Replacing $f$ by $-f$ gives the other two sides. Hence $\sum_j(-1)^{j-1}A_j(p)A_j(q)$ is the difference of the integrals of $Q_p(x)\,dQ_q(y)$ along the two paths. Expanding $x$ and $y$ as integrals of the velocities writes it as a combination of the ordered integrals above with at most $\deg p+\deg q+2$ factors, an odd number of them $f$, so it vanishes for $\deg p+\deg q\le L-3$. The theorem supplies neither integer corners nor the weight condition \eqref{eq:antichain}. These are the subject of the rest of this section.

\subsection{Interpolation at a fractional point}
For $0\le x\le m$ put $\rho(x)=1+\sqrt{\min(x,m-x)}$. For real $t$ put $\Delta_t=\dist(t,\Z)$, $a=\lfloor t\rfloor$ and $\lambda=t-a$. Write $\Lambda_tQ=(1-\lambda)Q(a)+\lambda Q(a+1)$ for linear interpolation, so $\Lambda_tQ=Q(t)$ at every integer.

\begin{lem}\label{lem:interp}
For all sufficiently large integers $m$ and every real $t\in[1,m]$ there are real numbers $c_{t,i}$, $1\le i\le m$, with $\sum_ic_{t,i}=0$, such that for every real polynomial $Q$ of degree at most $3\sqrt m$
\begin{equation}\label{eq:interp}
Q(t)-\Lambda_tQ=\sum_{i=1}^mc_{t,i}\,Q(i),\qquad
\sum_{i=1}^m|c_{t,i}|\bigl(1+\sqrt m\,|\theta(i)-\theta(t)|\bigr)^6\le C\,\frac{\Delta_t}{\rho(t)^2}.
\end{equation}
\end{lem}
The proof is in the appendix. For polynomials of degree $O(\sqrt m)$ bounded by one on the grid, the second derivative is $O(\rho(t)^{-2})$ at $t$. The right side of \eqref{eq:interp} reflects the resulting interpolation error. The sixth power controls how much weight the formula can use far from $t$ in the angular coordinate.

\subsection{Signed intervals and rectangles}
Round every $t_j$ to a random integer $X_j\in\{\lfloor t_j\rfloor,\lceil t_j\rceil\}$ with mean $t_j$, independently for different $j$. Then $\mathbb E\,Q(X_j)=\Lambda_{t_j}Q$, and $X_{j-1}\le X_j$ by Lemma~\ref{lem:grid}(a). Let $\mathcal G_j$ be the list of the nonempty intervals $I=[u,v)$ with $g_I=P[X_{j-1}=u,X_j=v]>0$. Thus $\sum_{I\in\mathcal G_j}g_I\le1$. Put $c_{t_0,i}=0$ for all $i$. This is consistent with \eqref{eq:interp} because $t_0=0$ is an integer. For the two endpoints $a\in\{j-1,j\}$ and every $i$ with $c_{t_a,i}\ne0$ and $i\ne\lfloor t_a\rfloor$ let $I$ be the interval between $\lfloor t_a\rfloor$ and $i$ with weight $e_I=\pm c_{t_a,i}$, where the sign is the product of $\sgn(i-\lfloor t_a\rfloor)$ and of $+1$ for $a=j$, $-1$ for $a=j-1$. Let $\mathcal E_j$ be the list of these intervals. Since $\sum_ic_{t,i}=0$, formula \eqref{eq:interp} reads $Q(t)-\Lambda_tQ=\sum_ic_{t,i}(Q(i)-Q(\lfloor t\rfloor))$, and for $Q=Q_p$ each difference is plus or minus the sum of $p$ over the interval between $\lfloor t\rfloor$ and $i$. Therefore, for every polynomial $p$ with $\deg p+1\le3\sqrt m$,
\begin{equation}\label{eq:Aj}
A_j(p)=\sum_{I\in\mathcal G_j}g_I\sum_{x\in I}p(x)+\sum_{I\in\mathcal E_j}e_I\sum_{x\in I}p(x).
\end{equation}
Write $w_I$ for $g_I$ or $e_I$, and let $\varepsilon_j=\sum_{I\in\mathcal E_j}|e_I|$. All intervals lie in $[0,m)$. Since $t_0=0$ and $t_1=1$ are integers, $\mathcal E_1$ is empty and $\mathcal G_1$ consists of $[0,1)$ with weight $1$. Every other interval of every list is contained in $[1,m)$. We also need the weight that these lists place far from the $j$-th square. For $0\le a\le L-1$ and $1\le j\le L-1$ put
\[
E_a=\sum_{i=1}^m|c_{t_a,i}|\bigl(1+\sqrt m\,|\theta(i)-\theta(t_a)|\bigr)^6,\qquad \bar\varepsilon_j=E_{j-1}+E_j .
\]
Then $\varepsilon_j\le\bar\varepsilon_j$, and $\bar\varepsilon_1=0$.

\begin{lem}\label{lem:eps}
$\bar\varepsilon_j\le C\min(j^2/L^2,1/j^2)$ for $2\le j\le L/2$, and $\bar\varepsilon_j\le C/(L-j)^2$ for $L/2<j\le L-1$. Consequently $|b_j|\bar\varepsilon_j\le Cj^2/L^2$ for all $j$ and $\sum_j|b_j|\bar\varepsilon_j\le CL^{-1/2}$.
\end{lem}
\begin{proof}
By Lemma~\ref{lem:grid}(b),(c) and monotonicity, $\min(t_a,m-t_a)\ge t_{\min(a,L-1-a)}\ge a'(a'+1)/\pi$ with $a'=\min(a,L-1-a)$, so $\rho(t_a)^2\ge(1+a')^2/4$. For $2\le a\le L/2$ we get $\rho(t_a)^2\ge a^2/16$ and $\Delta_{t_a}\le\min(\frac12,3a^4/L^2)$ by (c), so \eqref{eq:interp} gives $E_a\le C\min(1/a^2,a^2/L^2)$. Moreover $E_1=0$. For $a>L/2$ we get $E_a\le C/(L-a)^2$. Adding the two endpoints $a=j-1,j$ gives the bounds on $\bar\varepsilon_j$. For $j>L/2$ we have $|b_j|\le(1+\cos(j\alpha))/(1+\cos\alpha)\le C(L-j)^2/L^2$, so $|b_j|\bar\varepsilon_j\le C/L^2$ there. Summing $j^2/L^2$ over $j\le\sqrt L$, $1/j^2$ over $\sqrt L<j\le L/2$ and $C/L^2$ over the rest gives $CL^{-1/2}$.
\end{proof}

Keeping repeated intervals as distinct entries, define the list of rectangles $I\times I'$, where $1\le j\le L-1$ and $I,I'$ range independently over $\mathcal G_j\cup\mathcal E_j$, with weight $b_jw_Iw_{I'}$. Call a rectangle \emph{baseline} if $I,I'\in\mathcal G_j$ and a \emph{correction} otherwise, and call $j$ its index. Let $F=\sum b_jw_Iw_{I'}\one_{I\times I'}$. By \eqref{eq:Aj},
\[
\sum_{x,y}F(x,y)p(x)q(y)=\sum_{j=1}^{L-1}b_jA_j(p)A_j(q),
\]
which vanishes for $\deg p+\deg q\le h-2$ with $h=L-\beta-1$ by Lemma~\ref{lem:identity}. The degree restriction of \eqref{eq:Aj} holds because $h<L<\pi\sqrt{m/2}<3\sqrt m$. The only rectangle containing $(0,0)$ is the \emph{first square} $[0,1)\times[0,1)$, of index $1$ and weight $b_1=1$, so $F(0,0)=1$. By Lemmas~\ref{lem:twocolour} and~\ref{lem:chains}, $H(n)\ge L-\beta-1$ will follow once the list satisfies the antichain condition \eqref{eq:antichain}.

\subsection{The antichain condition}
In checking \eqref{eq:antichain}, weight always means the sum of absolute weights. The total weight of all corrections of index $j$ is at most $|b_j|(2\varepsilon_j+\varepsilon_j^2)\le C|b_j|\bar\varepsilon_j$, so by Lemma~\ref{lem:eps}
\begin{equation}\label{eq:total}
\text{the total weight of all corrections is at most }CL^{-1/2}.
\end{equation}

\emph{Baseline rectangles.} Let $(X_j)$ and $(Y_j)$ be two independent copies of the rounded sequence. The nonempty rectangles $[X_{j-1},X_j)\times[Y_{j-1},Y_j)$, $1\le j\le L-1$, form a chain, because both sequences are nondecreasing. The baseline rectangle $I\times I'$ of index $j$ belongs to this random chain with probability $g_Ig_{I'}$. An antichain $A$ meets the chain in at most one element, so $\sum g_Ig_{I'}\le1$ over the baseline rectangles of $A$. If $j_0$ is the least index of a baseline rectangle of $A$, the baseline weight of $A$ is therefore at most $|b_{j_0}|$.

\emph{Localization.} Let $R_0$ be a baseline rectangle of index $j_0$ with $2\le j_0\le L/4$. We claim that
\begin{equation}\label{eq:local}
\text{the total weight of the corrections incomparable with }R_0\text{ is at most }C_*\,j_0^2/L^2
\end{equation}
with an absolute constant $C_*$. Both sides of $R_0$ are contained in $[\lfloor t_{j_0-1}\rfloor,\lceil t_{j_0}\rceil)$. Take a correction $I\times I'$ of index $j\ge j_0+2$. Baseline intervals of index $j$ start at $X_{j-1}\ge\lceil t_{j_0}\rceil$, and a correction interval between $\lfloor t_a\rfloor$ and $i$, $a\in\{j-1,j\}$, starts at or after $\lceil t_{j_0}\rceil$ unless $i<\lceil t_{j_0}\rceil$. If both $I$ and $I'$ start at or after $\lceil t_{j_0}\rceil$ then $R_0\prec I\times I'$. So an incomparable correction contains, in one of its two coordinates, a correction interval with $i<t_{j_0}$, and then by Lemma~\ref{lem:grid}(d)
\[
\sqrt m\,(\theta(t_a)-\theta(i))\ \ge\ \sqrt m\,(\theta(t_{\min(a,\lfloor L/2\rfloor)})-\theta(t_{j_0}))\ \ge\ \tfrac2\pi\bigl(\tfrac14(j-j_0)-1\bigr),
\]
where for $a>L/2$ we used $\lfloor L/2\rfloor-j_0\ge L/4-1\ge(j-j_0)/4-1$. Hence $1+\sqrt m|\theta(i)-\theta(t_a)|\ge c(1+|j-j_0|)$. Symmetrically, a correction of index $j\le j_0-2$ precedes $R_0$ unless one of its coordinates is a correction interval with $i>\lfloor t_{j_0-1}\rfloor$, and then $\sqrt m(\theta(i)-\theta(t_a))\ge\frac2\pi(j_0-1-j)$. By the definition of $\bar\varepsilon_j$ the total weight $\sum|e_I|$ of the correction intervals of index $j$ that reach this far is at most $C(1+|j-j_0|)^{-6}\bar\varepsilon_j$. This also holds trivially for $|j-j_0|\le1$. Either coordinate can be the one that reaches this far, and the other contributes a factor at most $1+\varepsilon_j\le C$. So the incomparable corrections of index $j$ have weight at most $C|b_j|\bar\varepsilon_j(1+|j-j_0|)^{-6}\le C(j^2/L^2)(1+|j-j_0|)^{-6}$, and summing over $j$ with $j^2\le2j_0^2+2(j-j_0)^2$ gives \eqref{eq:local}. The constant does not depend on $\beta$, since only $|b_j|\le1$ and $|b_j|\le C(L-j)^2/L^2$ were used.

\emph{Every antichain has weight at most $1$.} Let $A$ be an antichain. If it contains no baseline rectangle, its weight is at most $CL^{-1/2}\le1$ by \eqref{eq:total}. Otherwise let $j_0$ be the least index of its baseline rectangles and fix one, $R_0$, of index $j_0$.

If $j_0=1$, then $R_0$ is the first square, which precedes every other rectangle of the list, so $A=\{R_0\}$ has weight $1$.

If $j_0>L/4$, then $|b_{j_0}|\le(1+\cos(\pi/4))/(1+\cos\alpha)\le0.9$, and the weight of $A$ is at most $0.9+CL^{-1/2}\le1$.

Let $2\le j_0\le L/4$ and $u=(\cos\alpha-\cos(j_0\alpha))/(1+\cos\alpha)$, so that $|b_{j_0}|=(1-u)^\beta$. From $\cos\alpha-\cos(j\alpha)=2\sin(\frac{(j+1)\alpha}2)\sin(\frac{(j-1)\alpha}2)\ge\frac2{\pi^2}(j^2-1)\alpha^2$ we get $u\ge c_1j_0^2/L^2$ with $c_1=3/4$. If $\beta u\ge1$ then $|b_{j_0}|\le e^{-1}$ and the weight of $A$ is at most $e^{-1}+CL^{-1/2}\le1$. If $\beta u<1$ then $1-|b_{j_0}|\ge1-e^{-\beta u}\ge\frac12\beta u\ge\frac12\beta c_1j_0^2/L^2$, while the corrections in $A$ are incomparable with $R_0$ and weigh at most $C_*j_0^2/L^2$ by \eqref{eq:local}. With the fixed integer $\beta=\lceil2C_*/c_1\rceil$ the weight of $A$ is at most $1$.

This proves \eqref{eq:antichain} for all sufficiently large $m$, and hence $H(n)\ge L-\beta-1=c^*(2m)-\beta$ for $n\ge n_0$. Since $\arcsin(1/\sqrt{2m})=\arctan(1/\sqrt{2m-1})<1/\sqrt{2m-1}$,
\[
 H(n)>\tfrac\pi2\sqrt{n-2}-\beta-2>\tfrac\pi2\sqrt n-\beta-3
\]
for all sufficiently large $n$. Increase $n_0$ to cover the last estimate. Since $H(n)\ge1$ for $n\ge2$, Theorem~\ref{thm:main} follows with $K=\max(\beta+3,\frac\pi2\sqrt{n_0})$. Once the two disjoint sets of possible winners are fixed, feasibility is a linear program with rational data, so both laws can be taken with rational weights.

\section{Exact values and the two exceptional sizes}\label{sec:exact}

\paragraph{A finite test.}
Let $D(n,h)$ be the largest total variation distance between the full-menu winner distributions of two laws that agree through width $h$. Total variation is half the sum of absolute differences, or equivalently the largest difference in probability of a set $R$ of names. If necessary, complement $R$ and exchange the laws. We can therefore assume $1\le a=|R|\le n/2$, taking any such set if the distance is zero. Colour $R$ red and the other $b=n-a$ names blue. Averaging both laws over permutations within each colour preserves agreement and the difference in probabilities of a red winner. The resulting laws are uniform labellings of two laws on words.

For these laws agreement through width $h$ is equivalent to \eqref{eq:moments}. Indeed, the proof of Lemma~\ref{lem:twocolour} gives agreement from the moments regardless of $F(0,0)$. Conversely, for $0\le i<a$, $0\le j<b$ and $i+j\le h-2$, the menu with $i+1$ reds and $j+1$ blues tests the product $\binom{a-1-x}{i}\binom{b-1-y}{j}$. The triangular change of basis gives every monomial $x^iy^j$ in this range. Higher powers of $x$ can be replaced on its grid by polynomials of degree below $a$ and likewise for $y$ and $b$, without raising the total degree.

Thus $D(n,h)$ is the largest, over these splits, of the maxima of $F(0,0)$ subject to \eqref{eq:moments}. All maxima are attained by compactness, and $H(n)\ge h$ exactly when $D(n,h)=1$. Bounding shares by linear programs over ranking laws is familiar in partial identification \cite{Manski07}. Here each split needs only two $a\times b$ matrices. The possible comparison matrices of a single word law form an order polytope \cite[Corollary~1.3]{Stanley}. They are exactly the matrices in $[0,1]^{a\times b}$ weakly decreasing in $x$ and weakly increasing in $y$. Necessity follows from the order of the letters. For sufficiency, threshold the entries at a common uniform random number in $(0,1)$. In the resulting zero-one matrix the initial runs of zeros in successive rows have nondecreasing lengths. Place each red letter after that many blues, breaking ties by red index. This word realizes the thresholded comparisons, whose means are the original entries. Taking $F$ to be the difference of the two matrices gives a rational linear program. There are $2ab$ variables and at most $10ab$ weak inequalities per split. Indeed, each entry has two bounds and at most two adjacent comparisons to impose. At most $ab$ mixed binomial moments remain, each giving two inequalities.

\paragraph{Separating the two starting letters.}
Write $S[w]$ for the sum of $S(x,y)$ over the pairs for which red $x$ precedes blue $y$ in a word $w$. If $S$ is a polynomial of total degree at most $h-2$, then \eqref{eq:moments} gives $S[w]$ the same mean under both laws. A strict separation of the scores of all R-starting words from all B-starting words therefore excludes a gap of $1$. Conversely, when a gap of $1$ is impossible, the convex hulls of the score vectors for the two starting letters, using all monomials of degree at most $h-2$, are disjoint. Strict separation of these finite polytopes provides such a polynomial.

To check the separation, after reading $r$ reds and $s$ blues assign each new pair its score when its blue letter is read. The largest remaining score satisfies
\[
 V(r,s)=\max\left\{V(r+1,s),\; V(r,s+1)+\sum_{x<r}S(x,s)\right\}.
\]
Set $V(a,b)=0$ and omit moves past the boundary. The maxima for the two initial letters are $V(1,0)$ and $V(0,1)$. Replacing the maximum by a minimum gives the two minima.

\begin{table}[t]
\centering\small
\begin{tabular}{rrll}
\toprule
$n$ & $h$ & zeros $Z$ & $\sum_{r=1}^{n-1}|p(r)|$\\
\midrule
15 & 5 & 3, 7, 11, 14 & $<0.97403$\\
41 & 9 & 3, 8, 14, 20, 26, 32, 37, 40 & $<0.98997$\\
59 & 11 & 3, 8, 14, 21, 29, 37, 44, 50, 55, 58 & $<0.99653$\\
69 & 12 & 3, 8, 14, 22, 30, 38, 46, 54, 60, 65, 68 & $<0.99381$\\
80 & 13 & 3, 8, 15, 22, 31, 40, 48, 57, 64, 71, 76, 79 & $<0.99612$\\
132 & 17 & 3, 8, 15, 23, 33, 43, 54, 66, 77, 88, 98, 108, 116, 123, 128, 131 & $<0.99768$\\
147 & 18 & 3, 8, 15, 23, 33, 43, 55, 67, 79, 91, 103, 113, 123, 131, 138, 143, 146 & $<0.99770$\\
\bottomrule
\end{tabular}
\caption{The polynomial $p(r)=\prod_{z\in Z}(1-r/z)$ has degree $h-1$ and $p(0)=1$, and shows that $c_0(n)<h$. For $n=15$ the sum is $75/77$.}\label{tab:zeros}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
\emph{Lower bounds.} For each $h=2,\dots,17$ and its first $n$ in Table~\ref{tab:exact} the ancillary files give two laws on words with $a=\lfloor n/2\rfloor$ and $b=\lceil n/2\rceil$. They start with opposite colours and have rational weights satisfying \eqref{eq:moments}. For example, to check agreement directly, sum $\binom{r}{k-1}\binom{s}{l}$ over the red letters of a word, where $r,s$ now count red and blue letters \emph{after} the given letter. This counts selections of $k$ reds and $l$ blues whose first letter is red. Comparing the two weighted sums for $k,l\ge1$ and $k+l\le h$ verifies every mixed menu. The monochromatic menus agree by symmetry. For $n=4$ the two laws are the single words RBBR and BRRB, as in \cite[Theorem~5.1]{CKT}, and for $n=7$ they are the words in Example~\ref{ex:seven}. Both $H$ and $c_0$ are nondecreasing in $n$, since a new name can be put last and a zero coefficient can be appended.

\emph{Upper bounds from the polynomial problem.} By Lemma~\ref{lem:rank} and monotonicity, $c_0(n)<h$ implies $H(n')<h$ for all $n'\le n$. Proposition~\ref{prop:werby} gives $c_0(n)<h$ for every $n$ below the entry of the last row of Table~\ref{tab:exact}. This proves the entries of the first row except those for $h=5,9,11,12,13,17$, which need $c_0(n)<h$ at $n=15,41,59,69,80,132$, and those for $h=14$ and $h=16$. If a polynomial $p$ of degree less than $h$ has $p(0)=1$ and $\sum_{r=1}^{n-1}|p(r)|<1$, then no $u$ with $u_0=1$ and $|u_r|\le1$ is orthogonal to $p$, so $c_0(n)<h$. Table~\ref{tab:zeros} gives these six polynomials and one more excluding width $18$ at $n=147$. Thus $17\le H(147)\le c_0(147)<18$. These seven sizes have $c_0(n)=c^*(n)-1$ in Werby's computation \cite[p.~2 and Section~5]{Werby}.

\emph{The sizes $n=92$ and $n=118$.} The corresponding values of $c_0(n)$ are $14$ and $16$. The upper bounds follow from Proposition~\ref{prop:werby}. For the lower bounds the ancillary files give integer sequences whose first terms are positive and dominate the other terms in absolute value. Each sequence annihilates all monomials of degree less than the stated order. Dividing by its first term gives the required coefficients.

For $(n,h)=(92,14)$ and $(118,16)$, every split $1\le a\le n/2$ has a separating polynomial $S_a$ of total degree at most $h-2$. Let $r_-,r_+$ be the least and greatest scores on R-starting words, and $b_-,b_+$ the corresponding extremes on B-starting words. In every case $r_->b_+$. If the probabilities of a red full-menu winner are $p,q$, equality of mean scores implies
\[
 r_--b_+\le (1-p)(r_--b_-)+q(r_+-b_+).
\]
Consequently $1-(p-q)\ge (r_--b_+)/\max\{r_--b_-,r_+-b_+\}$. The minimum of this ratio over the splits exceeds $11/10000$ and $8/10000$, respectively. These upper bounds $D(92,14)<0.9989$ and $D(118,16)<0.9992$ prove both exceptions. The bounds on $\frac\pi2\sqrt n-H(n)$ follow by evaluating at the two ends of each constant block of Table~\ref{tab:exact}. The minimum is at $105$ and the maximum at $15$.
\end{proof}

So the moment and coefficient conditions on $u$ in Lemma~\ref{lem:rank} do not suffice for disjoint full-menu winners. The following identity shows what they miss. For two laws on words of length $n$ let $u_r$ be the difference between the probabilities that position $r$ is red. Then
\[
 \sum_{r=0}^{n-1}u_rz^r=(1-z)\sum_{x,y}F(x,y)z^{x+y}.
\]
To see this, exchange two neighbouring letters BR of a word for RB, where B is blue $y$ and R is red $x$. The red letter moves from position $x+y+1$ to $x+y$, and only the comparison of red $x$ with blue $y$ changes. Such exchanges and their inverses connect all words with the same letters. Hence $(1-z)^h$ divides the left side exactly when $\sum_{x,y}F(x,y)(x+y)^j=0$ for $0\le j\le h-2$. The conditions on $u$ test $F$ only against polynomials in $x+y$, while \eqref{eq:moments} requires all polynomials in $x$ and $y$ of total degree at most $h-2$. For example, the single words RBRBBRBRB and BRRRBBBBR satisfy the conditions on $u$ for $h=3$. But on a menu of two red names and one blue name the winner is red with probability $25/30$ under the first law and $24/30$ under the second.

\paragraph{When mixtures help.}\label{par:mixtures}
The $h$-deck of a word lists all subsequences of length $h$ with multiplicities. For words of common length at least $h$, equality of $h$-decks implies equality of all shorter decks by counting extensions of a subsequence \cite[p.~337]{DudikSchulman}. Hence it implies agreement through width $h$ by the red-letter count above. The same holds for two laws on words with equal mean $h$-decks, which are the fractional decks of \cite[Section~6]{CGKPT}. The shortest distinct pairs of words with equal $h$-decks have lengths $4,7,12,16$ for $h=2,\dots,5$ \cite[Table~2]{Manuch}, $30$ for $h=6$ \cite[Theorem~7]{Decks} and $48$ for $h=7$ \cite[Theorem~1]{Song}. Their initial letters differ. Indeed, after deleting a common initial letter, the shorter words would still have equal decks through length $h$. Induct on the subsequence length, subtracting the occurrences that use the deleted letter. For a subsequence of length $j$ beginning with that letter, the subtracted count is the number of occurrences of its length-$(j-1)$ suffix in the shortened word. Thus single words attain the first row of Table~\ref{tab:exact} for $h=2,3,5$.

For $h=4$ or $6\le h\le17$, take the first $n$ in Table~\ref{tab:exact}. Suppose two laws as in Section~\ref{sec:twocolour} agree through width $h$ and have disjoint full-menu winner supports. At least one of them must mix words. To see this, assume each uses a single word. Every name is coloured, since deleting uncoloured names from the bottom would give such laws on fewer names. Uniform labelling forces opposite initial letters, so the coefficients $u_r$ in Lemma~\ref{lem:rank} belong to $\{-1,0,1\}$. Thus $f(z)=\sum_{r=0}^{n-1}u_rz^r$ has height one, $f(0)=1$ and $(1-z)^h\mid f$. The least degrees of such polynomials have been computed. They are $3,6,11,15,22,30,41,48,61$ for $h=2,\dots,10$ \cite[Tables~1--2]{BorweinMossinghoff}. For $h=11,\dots,17$ the degrees $69,93,112,120,141,159,185$ occur in \cite[Table~1]{BorweinMossinghoff}, and they are least by computations of Fuller and Lebed recorded in \cite{OEIS}. For the thirteen widths considered here the least degrees exceed $n-1$, which already excludes single words. We give short certificates that do not depend on these searches.

We use the prime criterion of Borwein and Mossinghoff \cite[Theorem~3.5]{BorweinMossinghoff}. For a prime $p\le h$ put $M=p^{\lfloor(h-1)/(p-1)\rfloor}$. If $n\le p(M-1)+1$, the sum of the $u_r$ in each residue class modulo $p$ vanishes. Indeed, modulo $z^p-1$ we have $(1-z)^p\equiv p(1-z)Q(z)$ for an integer polynomial $Q$, since $(1-z)^p-(1-z^p)$ has coefficients divisible by $p$ and vanishes at $1$. Applying this reduction repeatedly to $(1-z)^h$ shows that every residue sum is a multiple of $M$. At most one class has $M$ terms and all other classes have fewer. Since $f(1)=0$, all the sums vanish.

For each of the thirteen sizes the ancillary files give such a prime and integers $c_1,\dots,c_{h-1}$. With $T_j(\cos t)=\cos(jt)$ form
\[
 P(r)=\sum_{j=1}^{h-1}c_j T_j(1-2r/(n-1)).
\]
Subtract from $P(r)$ the lower median of its values in the residue class of $r$ among $0,\ldots,n-1$, obtaining $w_r$. In all thirteen cases $\sum_{r=1}^{n-1}|w_r|<0.998\,w_0$. This is an integer check after multiplication by $(n-1)^{h-1}$. For example, at $(n,h)=(11,4)$ take $p=2$ and $(c_1,c_2,c_3)=(356,266,144)$. By the moment and residue conditions $\sum_ru_rw_r=0$, contradicting $u_0=1$ and $|u_r|\le1$.

Single words can agree through width $h$ without having equal $h$-decks. The words
\[
 \mathrm{RBBBRRRBBRBBBRBBRRRBBBR}\qquad\text{and}\qquad\mathrm{BRRBRBBBBRRBRRBBBBRBRRB}
\]
have length $23$ and agree through width $6$, where equal decks need $30$ letters. By this pair, the pairs above and the least degrees of height-one polynomials, the shortest single words with different initial letters that agree through width $h$ have lengths $4,7,12,16,23$ for $h=2,\dots,6$, one more than those degrees. At $h=6$ laws that mix words need only $21$ names.

\begin{prop}[All proper menus]\label{prop:proper}
For $n\ge2$, $D(n,n-1)=1/\binom{n-1}{\lfloor(n-1)/2\rfloor}$.
\end{prop}
\begin{proof}
Write $B=\binom{n-1}{\lfloor(n-1)/2\rfloor}$. For the red set attaining the distance, the argument of Lemma~\ref{lem:rank} gives a polynomial of degree at most $n-1$ divisible by $(1-z)^{n-1}$, with constant term $D(n,n-1)$. Its largest coefficient in absolute value is $BD(n,n-1)\le1$.

For attainment put $a=\lfloor n/2\rfloor$, $b=n-a$, $p=a-1$, $q=b-1$. On the $a\times b$ grid give the unit square at $(x,y)$ weight
\[
 F(x,y)=B^{-1}(-1)^{x+y}\binom px\binom qy .
\]
The mixed moments through degree $n-3=p+q-1$ vanish by finite differences in at least one coordinate. To apply Lemma~\ref{lem:chains}, put $z=q-y$. An antichain contains at most one cell on each line $x+z=t$, since distinct cells there increase together in $x$ and $y$. When $q=p$, the product $\binom px\binom pz$ on this line is largest when $|x-z|\le1$, by the ratios of consecutive binomial coefficients. Summing these maxima gives
\[
 \sum_{k=0}^p\binom pk\left(\binom pk+\binom p{k+1}\right)
 =\binom{2p+1}p=B .
\]
When $q=p+1$, Pascal's identity bounds the sum of maxima by twice this sum for $q=p$, using lines $t$ and $t-1$. Now $2\binom{2p+1}p=\binom{2p+2}{p+1}=B$. Thus every antichain has absolute weight at most one. Lemma~\ref{lem:chains} now realizes $F$ by two laws. They agree on all proper menus by \eqref{eq:moments} and the finite test above, and $F(0,0)=1/B$.
\end{proof}

\section{Laws with few rankings}\label{sec:open}

The laws of Section~\ref{sec:construction} are spread over very many rankings. Laws with small support can hide much less.

\begin{prop}\label{prop:sparse}
Let two ranking laws agree through width $h$ and have different full-menu shares, and put $q=2^{h-1}$.
\begin{enumerate}
\item[(a)] Each law gives positive probability to at least $q$ rankings.
\item[(b)] If each law gives positive probability to at most $q$ rankings, then each is uniform on exactly $q$ rankings, the number of names whose full-menu shares differ is even, say $2r$, and the total variation distance of the full-menu winners is $r/q$. In particular disjoint winner supports require $n\ge2^h$.
\item[(c)] For $n=2^h$ there are two laws, each uniform on $q$ rankings, that agree through width $h$ and have disjoint full-menu winner supports.
\end{enumerate}
\end{prop}

Part (a) follows from the proof of Nunley's finite-electorate theorem \cite[Theorem~14]{Nunley}. For a name $x$ whose full-menu shares differ, the difference between the two laws of the set of names ranked below $x$ is a nonzero null $(h-1)$-design. Frankl and Pach \cite[Theorem~1 and Proposition~2]{FranklPach} prove a bound of $2^h$ nonzero terms and give the alternating-sign argument used below. The bound on the combined support also follows from \cite[Theorem~13]{DOS}. At equality, for a single name with equal weights, the sets of names below it form a trade of least volume. Such trades are described in \cite{Hwang} for sets of one size and in \cite[Lemma~4]{Trades} in general. Part (b) tracks the consequences for several names at once.

In particular, if one law uses fewer than $2^{h-1}$ rankings, its shares through width $h$ determine its full-menu shares even among unrestricted laws. For comparison, the smallest $l$ such that the joint distributions of all groups of $l$ pairwise comparisons determine every mixture of $k$ rankings on sufficiently many names is $\lfloor\log_2k\rfloor+1$ \cite[Theorem~2.6]{MaoWu}. Part (c) has the width and number of names of \cite[Theorem~5.1]{CKT}. If the two groups of names there are the binary strings with an even and with an odd number of ones, its $2^{h-1}$ rankings per law are among the $((n/2)!)^2$ used there. For $h=2$ it gives the example of Section~\ref{sec:question}.

\begin{proof}
(a) Let $x$ be a name whose full-menu shares differ. For a set $S$ of other names let $\mu(S)$ be the probability that $x$ is ranked above all of $S$, that is, the share of $x$ on the menu $S\cup\{x\}$. Take $S$ of least size $k$ with $\mu_P(S)\ne\mu_Q(S)$, and let $\delta$ be the difference. Then $k\ge h$. For $T\subseteq S$ let the \emph{cell} of $T$ be the event that $x$ is above the members of $T$ and below those of $S\setminus T$. Its probability is $\sum_{T\subseteq U\subseteq S}(-1)^{|U|-|T|}\mu(U)$, so its difference between the laws is $(-1)^{k-|T|}\delta$. Exchange the two laws if necessary to have $\delta>0$. Then the law $P$ charges each of the $2^{k-1}$ cells with $k-|T|$ even and $Q$ each of the other $2^{k-1}$ cells. Rankings in different cells are different.

(b) Now $k=h$, each law has exactly one ranking in each cell of its parity and none elsewhere, and each such ranking has probability $|\delta|$ under its law, so $|\delta|=1/q$ and both laws are uniform. A ranking with $x$ on top lies in the cell $T=S$, which contains one ranking of the two supports together. Moreover, $x$ is on top of some ranking, since its shares differ. So each name with differing shares is the top of exactly one of the $2q$ rankings and its shares differ by $1/q$. The differences sum to zero, so $r$ such names are tops under each law, and the distance is $\frac12\cdot2r/q$.

(c) Let the names be the binary strings of length $h$. For a string $s$ let $\sigma_s$ rank the names by increasing lexicographic order of the bitwise exclusive-or $v\oplus s$. Its top is $s$. Let $P$ be uniform on the $\sigma_s$ with an even number of ones in $s$ and $Q$ uniform on those with an odd number. The winners are the even strings under $P$ and the odd strings under $Q$. In $\sigma_s$ the order of two names $v,v'$ depends only on the bit of $s$ at the first position where they differ. For a menu of $k\le h$ names these positions are the levels of the branching vertices of the binary tree spanned by the $k$ strings, and there are at most $k-1$ of them. Any $h-1$ coordinates of $s$ are independent uniform bits under both laws. So the whole relative order of the menu, and in particular its winner, has the same distribution under $P$ and $Q$.
\end{proof}

So two laws that agree through width $h$ and have different full-menu shares need at least $2^{h-1}$ rankings each. With exactly that many, their full-menu winners can be disjoint only if $n\ge2^h$, whereas $(2h/\pi)^2+O(h)$ names suffice without a limit on the number of rankings.

\paragraph{Support at the optimal width.}
Put $h=H(n)$ and $d=\sum_{j=2}^h(j-1)\binom nj$. For any two laws agreeing through $h$ with different full-menu shares, Proposition~\ref{prop:sparse} and Theorem~\ref{thm:main} require at least $2^{h-1}=\exp((\tfrac\pi2\log 2)\sqrt n+O(1))$ rankings per law.

Conversely, some such pair has disjoint winner supports and uses at most $d+2$ rankings \emph{in total}. For a single law, Matou\v{s}ek and Stojakovi\'c \cite[Theorem~2(i)]{MatousekStojakovic} apply the method of Koller and Megiddo \cite{KollerMegiddo}. Fixing normalization and all but one share per menu and taking a basic feasible solution preserves the reports with at most $d+1$ rankings. For the joint bound, start with a pair witnessing $H(n)$ and allow each law to reweight only the rankings in its own support. Impose the two normalizations and $d$ equalities between corresponding shares, allowing their common values to change. In a basic feasible solution the columns corresponding to positive weights are linearly independent. Thus at most $d+2$ weights are positive, and disjoint winners are preserved. The weights are rational since the equations have integer coefficients and right sides.

Applying the binomial theorem at $h/n\le1$ gives
\[
 d+2\le(h+1)\sum_{j=0}^h\binom nj
 \le(h+1)(n/h)^h(1+h/n)^n
 \le(h+1)(en/h)^h .
\]
Since $y(1-\log y)\le1$ for $y=h/\sqrt n>0$, we have $h\log(en/h)\le\tfrac h2\log n+\sqrt n$. Thus $\log(d+2)\le\tfrac\pi4\sqrt n\log n+3\sqrt n$ by Theorem~\ref{thm:main} and $\log(1+h)\le h$.

\paragraph{What remains open.}
Can two laws with disjoint winners agree through $H(n)$ using only $e^{O(\sqrt n)}$ rankings? Two other questions concern the additive gap. Is $\frac\pi2\sqrt n-H(n)$ at most $3$ for all $n$? Can $c_0(n)-H(n)$ ever exceed $1$?

For $C\sqrt n\le h\le n-1$ with $C$ sufficiently large, $\log D(n,h)=-\Theta(h^2/n)$. If $h\le cn$ with $c>0$ sufficiently small, this follows from Nunley's bounds \cite[Theorem~3]{Nunley}. Take $s=n$, $t=1$ and small-submenu lists, which are precisely the separate shares in our problem. The optimal worst-case prediction error lies between $D(n,h)/2$ and $D(n,h)$ by the triangle inequality and by choosing any compatible law. In the width bound $\Theta(\min\{n,\sqrt{n\log(1/\epsilon)}\})$ put $\epsilon=\exp(-\gamma h^2/n)$. For a sufficiently small fixed $\gamma>0$ width $h$ suffices, and for a sufficiently large one it does not. Choosing $C$ large and $c$ small keeps $\epsilon\le1/4$ and $\sqrt{n\log(1/\epsilon)}<n$ in both cases. If $cn<h\le n-1$ and $n$ is large, then $D(n,h)$ lies between $D(n,n-1)\ge2^{1-n}$ (Proposition~\ref{prop:proper}) and $D(n,\lfloor cn\rfloor)=e^{-\Theta(n)}$, since $D(n,h)$ does not increase with $h$. The remaining $n$ affect only the constants, because $0<D(n,h)<1$ for $H(n)<h\le n-1$.

\paragraph{Verification and computation.}
Theorems~\ref{thm:main} and~\ref{thm:exact} are proved in Lean~4. The proof of Theorem~\ref{thm:main} uses angular quadrature for Proposition~\ref{prop:werby} and real polynomial estimates for the weighted interpolation and the correction of the rounded grid. For Theorem~\ref{thm:exact}, the formal proof checks the comparison matrices for all sixteen lower bounds and the integer certificates for the upper bounds, including the score recursion on all $105$ exceptional splits. The reduction to colour splits, the separation criterion, the attainments by single words for $h=2,3,5$ and their exclusion at the other thirteen sizes, Propositions~\ref{prop:proper} and~\ref{prop:sparse} and the support bounds at $H(n)$ are also formalized.

For the first bound in \eqref{eq:explicit}, the formal proof covers $n\le295$. The general bound uses \cite[Corollary~1.2]{Werby}, and the logarithmic estimate for $D(n,h)$ uses \cite[Theorem~3]{Nunley}.

The ancillary files contain the sixteen pairs of laws, the seven zero sets of Table~\ref{tab:zeros}, two integer sequences and $46+59$ separating polynomials. In each pair the weights are positive integers with a common denominator for both laws. The polynomials have integer coefficients in the basis $g_{a,i}(x)g_{b,j}(y)$ for $0\le i<a$, $0\le j<b$, $i+j\le h-2$, where
\[
 g_{N,i}(x)=\sum_{k=0}^i(-1)^{i-k}\binom{N-1-k}{i-k}\binom{i+k}{i}\binom{x}{k}.
\]
Thus all the scores used in the recursion are integers. Two independent programs verify the certificates, the thirteen tests for single words and the two words of length $23$. Every comparison on which a result depends is between integers or rational numbers.

\paragraph{Research and writing disclosure.}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon contributed substantially to the literature search, formulation of the results, proofs, examples, Lean formalization, computational checks and drafting of this paper.

\appendix
\section{Proof of the interpolation lemma}

\begin{lem}[Polynomials bounded on the integer grid]\label{lem:gridbound}
For every $D\ge1$ there are $m_D$ and $C_D$ such that for $m\ge m_D$ every real polynomial $S$ of degree at most $D\sqrt m$ with $|S(i)|\le1$ for all integers $1\le i\le m$ satisfies $\max_{[0,m]}|S|\le C_D$.
\end{lem}
This follows from the theorem of Coppersmith and Rivlin \cite{CoppersmithRivlin} on $[1,m]$, followed by the ellipse bound below on the remaining unit interval. For small $D$ the grid estimate on $[1,m]$ is already in \cite[Satz~1]{EhlichZeller}. We give a proof to keep the paper self-contained. We use the following standard bound. For $z\in\mathbb C$ let $\lambda_m(z)=\arcosh\bigl((|z|+|z-m|)/m\bigr)$. If $S$ is a polynomial of degree $d$, then
\begin{equation}\label{eq:ellipse}
|S(z)|\le e^{d\lambda_m(z)}\max_{[0,m]}|S|.
\end{equation}
Indeed, write $2z/m-1=(w+w^{-1})/2$ with $|w|\ge1$, so that $\log|w|=\lambda_m(z)$. The function $S(z)w^{-d}$ is holomorphic in $|w|>1$ including $\infty$, and on $|w|=1$ its modulus is at most $\max_{[0,m]}|S|$. Apply the maximum principle.

\begin{proof}[Proof of Lemma~\ref{lem:gridbound}]
Fix an integer $\ell$ with $3^{-\ell}e^{4D\sqrt\ell}\le\frac12$ and let $m\ge\ell$. Let $M=\max_{[0,m]}|S|=|S(t)|$. Choose $\ell$ integers in $[1,m]$ at distance at most $\ell$ from $t$, and let $\Pi$ be the polynomial of degree less than $\ell$ that interpolates $S$ at these nodes. Then $|\Pi(t)|\le\ell^\ell$, because each Lagrange basis polynomial is a product of at most $\ell-1$ factors $(t-k)/(k'-k)$ of modulus at most $\ell$. By Hermite's formula,
\[
S(t)-\Pi(t)=\frac1{2\pi i}\oint_{|z-t|=4\ell}\frac{S(z)}{z-t}\prod_k\frac{t-k}{z-k}\,dz ,
\]
the product being over the nodes. On the circle $|t-k|/|z-k|\le\ell/(3\ell)$, and $|z|+|z-m|\le m+8\ell$, so $\cosh\lambda_m(z)\le1+8\ell/m$ and $\lambda_m(z)\le4\sqrt{\ell/m}$. By \eqref{eq:ellipse}, $|S(t)-\Pi(t)|\le3^{-\ell}e^{4D\sqrt\ell}M\le M/2$. Hence $M\le\ell^\ell+M/2$.
\end{proof}

\begin{lem}\label{lem:derivatives}
Fix $D\ge1$ and let $S$ be a real polynomial of degree at most $D\sqrt m$. Then $|S^{(r)}(x)|\le C_D'\,\rho(x)^{-r}\max_{[0,m]}|S|$ for $m\ge1$, $r=1,2$ and $0\le x\le m$.
\end{lem}
\begin{proof}
By Cauchy's estimate on the circle $|z-x|=\rho(x)/4$ and \eqref{eq:ellipse} it suffices that $\lambda_m(z)\le C/\sqrt m$ on this circle, that is, $|z|+|z-m|-m\le C$. Let $\mu=\min(x,m-x)$ and $z=x+\zeta$. If $\mu<4$ then $|\zeta|<3/4$ and $|z|+|z-m|\le m+2|\zeta|$. If $\mu\ge4$ then $|\zeta|=(1+\sqrt\mu)/4\le\mu/2$, and $\sqrt{A^2+E^2}\le A+E^2/(2A)$ with $A=x+\operatorname{Re}\zeta\ge x/2$ gives $|z|\le x+\operatorname{Re}\zeta+(\operatorname{Im}\zeta)^2/x$. Similarly $|z-m|\le m-x-\operatorname{Re}\zeta+(\operatorname{Im}\zeta)^2/(m-x)$. The sum exceeds $m$ by at most $2|\zeta|^2/\mu\le1$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:interp}]
For integer $t$ take all $c_{t,i}=0$. Let $t$ be noninteger, $a=\lfloor t\rfloor$, and $W(x)=(1+\sqrt m|\theta(x)-\theta(t)|)^{-6}$ for $0\le x\le m$. Consider the linear functional $\Phi(Q)=Q(t)-\Lambda_tQ$ on the space $V$ of real polynomials of degree at most $3\sqrt m$, with the norm $\|Q\|=\max_{1\le i\le m}W(i)|Q(i)|$ (a norm, since $3\sqrt m<m$). We show
\begin{equation}\label{eq:functional}
|\Phi(Q)|\le C\,\frac{\Delta_t}{\rho(t)^2}\,\|Q\| .
\end{equation}
By the Hahn--Banach theorem, applied to the image of $V$ in $\R^m$ under $Q\mapsto(Q(i))_i$, there are $c_{t,i}$ with $\Phi(Q)=\sum_ic_{t,i}Q(i)$ on $V$ and $\sum_i|c_{t,i}|/W(i)\le C\Delta_t/\rho(t)^2$. The constant polynomial gives $\sum_ic_{t,i}=\Phi(1)=0$. This is \eqref{eq:interp}.

\emph{A localizing polynomial.} Let $\nu=\lfloor\sqrt m/6\rfloor$ and $J(v)=\bigl|\frac1\nu\sum_{r=0}^{\nu-1}e^{irv}\bigr|^2=\sin^2(\nu v/2)/(\nu^2\sin^2(v/2))$ with removable singularities filled in, a nonnegative even trigonometric polynomial of degree $\nu-1$ with $J\le1$. Put
\[
P(x)=J\bigl(\theta(x)-\theta(t)\bigr)^3+J\bigl(\theta(x)+\theta(t)\bigr)^3 .
\]
As a function of $\varphi=\theta(x)$ this is an even trigonometric polynomial of degree at most $3(\nu-1)$, hence a polynomial in $\cos\varphi=1-2x/m$. Thus $P$ is a polynomial in $x$ of degree less than $\sqrt m/2$. From $|\sin(v/2)|\ge\dist(v,2\pi\Z)/\pi$ and $J\le1$ we get $J(v)\le\min\bigl(1,(\pi/(\nu\dist(v,2\pi\Z)))^2\bigr)\le C(1+\nu\dist(v,2\pi\Z))^{-2}$, and $\nu\ge\sqrt m/12$ for $m\ge36$. For angles $\varphi,\tau\in[0,\pi]$ the distance of $\varphi\pm\tau$ from $2\pi\Z$ is at least $|\varphi-\tau|$. Hence $0\le P(x)\le CW(x)$ on $[0,m]$. On the other hand, if $|x-t|\le1$ and $x\in[0,m]$ then $\sqrt m|\theta(x)-\theta(t)|\le\int_{\min(x,t)}^{\max(x,t)}(s^{-1/2}+(m-s)^{-1/2})\,ds\le4$, so $\nu|\theta(x)-\theta(t)|\le1$, every term $e^{irv}$ in the average defining $J(\theta(x)-\theta(t))$ has real part at least $\cos1$, and $P(x)\ge\cos^61=:c_2>0$.

\emph{The second derivative.} Let $\|Q\|\le1$. Then $|P(i)Q(i)|\le CW(i)|Q(i)|\le C$ at the integers $1\le i\le m$, and $PQ$ has degree at most $4\sqrt m$, so $\max_{[0,m]}|PQ|\le C$ by Lemma~\ref{lem:gridbound}. Also $\max_{[0,m]}|P|\le2$. By Lemma~\ref{lem:derivatives}, the first and second derivatives of $PQ$ and of $P$ at $x$ are at most $C\rho(x)^{-1}$ and $C\rho(x)^{-2}$. On $[a,a+1]$ we have $P\ge c_2$ and $\rho(x)\ge\rho(t)/2$, so differentiating $Q=(PQ)/P$ twice gives $|Q''|\le C/\rho(t)^2$ there. The error of linear interpolation is $\Phi(Q)=-\frac12Q''(\xi)(t-a)(a+1-t)$ for some $\xi\in(a,a+1)$, and $(t-a)(a+1-t)\le\Delta_t$. This proves \eqref{eq:functional}.
\end{proof}

{\small\raggedright\setlength{\bibsep}{2pt}
}

\end{document}